\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks,unicode,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Exponential boundary clustering and a closing canonical parent gap in normal one-site injective PEPS},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Preprint (main.tex and main.pdf) under CC BY 4.0. Software (verify.py) and documentation including README.md under MIT.}
}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\id}{\mathbb I}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\gap}{gap}
\DeclareMathOperator{\dist}{dist}

\title{Exponential boundary clustering and a closing canonical parent gap in normal one-site injective PEPS}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We construct normal one-site injective projected entangled pair states
whose open-square boundary states cluster exponentially while the
canonical parent gap closes. At every bond dimension $D\ge2$ a
two-colour construction also gives a uniform gap in the negative
logarithm of the boundary state and in the row transfer with traced
ends. The exposed half-cylinder rim clusters at every circumference.
For three colours ($D\ge3$), the axial transfer is uniformly gapped
and the joined cut clusters on straight odd cylinders and on cylinders
of period $(1,m)$ for every $m\ge3$. Straight even cylinders lose
both properties. The three-colour logarithmic gap persists in all
these geometries for $D\ge4$. On tori a surface cost for intermediate
colour densities separates two phases, even when one phase is itself
exponentially rare. The parent gap is exponentially small in the linear
size. Local droplets give zero gap within the selected plane state.
\end{abstract}

\section*{Introduction and results}

Let $\Gamma_R$ be the map from the dangling virtual legs of a finite region
$R$ to its physical Hilbert space. The positive operator and the state
\[
 G_R=\Gamma_R^\dagger\Gamma_R,\qquad
 \sigma_R=G_R/\tr G_R
\]
enter two different questions. How strongly can two separated boundary
observables in $\sigma_R$ correlate? How well do the orthogonal projections
onto overlapping PEPS ranges fit together? For injective maps the latter
projections are $\Gamma_R G_R^{-1}\Gamma_R^\dagger$. A direction of very
small trace weight can therefore matter for the second question.

Here is one way to see the effect of the inverse. In the two-colour
example with $D\ge3$, fix a neutral label $j$ on all but two distant
legs. Write $G_{ab}$ for the diagonal weight with the two remaining
labels $a,b$ at sites $v,w$. Section~\ref{sec:rare} shows that
\[
 \frac{G_{00}G_{jj}}{G_{0j}G_{j0}}
 =1+\Prob_{\rm free}(v\longleftrightarrow w).
\]
The connection probability stays bounded below. The logarithm of the
ratio thus detects a persistent interaction after conditioning on an
event exponentially rare in the perimeter. Ordinary covariance gives
that event exponentially little weight.

The parent construction for projected entangled pair states (PEPS)
and the connection with classical partition functions go back to
\cite{PGVCW,Schuch,Verstraete}. The critical injective example in
\cite{PGVCW} has algebraic correlations. Sahay, von Keyserlingk,
Verresen and Zhang \cite[Theorems 1--2]{Sahay} study decaying
observables with enforced gaplessness under aspect-ratio hypotheses,
with approximations in their second result. Here we keep one
injective tensor fixed, identify the virtual laws selected by traced
ends or by transport around a period, and estimate the gap of its
canonical sum of unit projectors.

Kastoryano, Lucia and P\'erez-Garc\'ia \cite[Theorem 10]{KLP} control
overlaps of PEPS ranges by compatible approximations to boundary
operators in a \emph{relative} norm. Their sufficient gap criterion
is consistent with our examples. A spacing at the top of the Gram
spectrum and decay of ordinary covariances leave the relative errors
uncontrolled. The question of a short-range Gibbs description of
boundary operators \cite[Conjecture 1 and Question 6]{CiracSurvey}
also concerns more than these two tests.

Earlier work of Liu~\cite{Liu} constructs an injective five-level Ising
PEPS on pinned-end cylinders combining a physical four-label record, a
two-copy swap, and a persistent logarithmic two-port difference after
rare virtual conditioning. In Liu's table, however, the column sums on
each leg are invariant under spin flip, so tracing the ends removes the
selecting field, and no canonical parent-gap estimate is derived. Here
the strict row-sum advantage $r_0>r_1$ preserves phase selection under
traced ends and drives both the transfer estimates and the parent-gap
closure. Under the uniformly local physical lift and bounded-depth
diagonalisation hypotheses of Kuang~\cite{Kuang}, a uniform open parent
gap would entail boundary-logarithm locality, which is obstructed by the
persistent mixed difference in Section~\ref{sec:rare}; neither work
supplies our exponential parent-gap rates or full two- and three-colour
families.

Throughout, the square lattice carries one and the same oriented tensor,
also at periodic identifications. Bonds are the unnormalised vectors
$\sum_{x=0}^{D-1}\ket{x}\otimes\ket{x}$. The physical dimension may
depend on the bond dimension $D$. For the parent we use loop-free
graphs. Each bond $e$ joins distinct sites. Its projector $P_e$ is
onto the two-site PEPS range obtained by contracting just that bond
and leaving the other six half-edges free. Parallel bonds give
separate translates of this single-bond term. We study
\[
 h_e=\id-P_e,\qquad H_X=\sum_{e\subset X}h_e .
\]
The gap is measured above the \emph{whole} kernel, with unit coefficient
per edge. A singleton has no pair term and no positive energy to test.
Periodic tensor contractions include the closing loop
at circumference one and both bonds at circumference two.
A transfer gap means $1-\max_{j>1}|\lambda_j|/\lambda_1$,
where $\lambda_1$ is the Perron root. A logarithmic gap of a state
$\sigma$ means the gap of $-\log\sigma$, equivalently the logarithm of
the ratio of its largest to its second eigenvalue, counted with
multiplicity. Uniform exponential clustering means that disjoint tests
$O_U,O_V$ satisfy
\[
 |\Cov_\sigma(O_U,O_V)|
 \le C\,|U|\,\norm{O_U}\norm{O_V} e^{-c\,\dist(U,V)}
\]
in the indicated boundary metric. The estimates also apply with the
supports interchanged. Positive constants $C,c$ may change with the
fixed tensor, independently of the linear sizes.

\begin{theorem}[Boundary states and parent gaps]\label{thm:main}
There are translation-invariant, one-site injective, hence normal, PEPS
with the following properties. The two-colour family has $D\ge2$ and
the three-colour family has $D\ge3$.
\begin{enumerate}
\item \emph{Open squares.} For both families $\sigma_R$ clusters
exponentially along the perimeter at every size. The strip row transfer
with both exterior ends traced has a uniform gap at every width.
The maximal boundary eigenvalue is simple with a uniform logarithmic
gap for two colours and for three colours at $D\ge4$.
The open $L\times L$ gap is $O(L^{-2})$. It is
$\exp[-\Theta(L)]$ for two colours at $D\ge3$ and three colours at
$D\ge5$. On square tori it is $\exp[-\Theta(L)]$ for both families
at all sufficiently large sides.
\item \emph{One-sided periodic rim.} The trace-normalised Perron
operator of a half-cylinder clusters at every circumference. The same
dimension conditions as on open squares give a uniform logarithmic gap.
The transfer \emph{parallel} to the rim in the finite-depth
approximations has a uniform modulus gap.
\item \emph{Two-sided straight cut.} For three colours at every odd
circumference the transfer \emph{down} the cylinder has a uniform gap
and the joined cut clusters exponentially. At $D\ge4$ its logarithmic
gap is uniform. On odd square tori the unique zero-energy states converge
locally, exponentially in the side, to the selected plane state. The
competing macroscopic phase has exponentially small probability.
\item \emph{Shifted cylinders.} The same three-colour tensor on
$\Z^2/\langle(1,m)\rangle$ has a uniform axial modulus gap and
exponential clustering of its two-sided cut for every $m\ge3$.
The cut has $m+1$ legs. Its logarithmic gap is uniform at $D\ge4$.
Closing also by $(2\lfloor m/2\rfloor,0)$ gives exponentially small
competing-phase probability and parent gap $\exp[-\Theta(m)]$.
\item \emph{Straight even control.} For the three-colour tensor the
axial transfer gap tends to zero along straight even circumferences and
the two-sided cut retains long-range correlations. Its logarithmic gap
at $D\ge4$ persists.
\item \emph{Infinite plane.} For both families the selected plane
state has zero spectral gap in its own representation, as witnessed
by local excitations.
\end{enumerate}
\end{theorem}

Even joint control of perimeter clustering, the top of the boundary
spectrum and the traced-end transfer therefore leaves room for a
closing gap. At $D=1$ the state is a product and the pair projectors
commute. The following guide distinguishes the four boundary laws.

\begin{description}
\item[Open square.] The law is $G_R/\tr G_R$ on the perimeter.
The row transfer in Section~\ref{sec:boundary} traces both ends of each row.
\item[Exposed rim.] For a positive unit Perron vector $v$ of the
straight transfer, one half gives $v/\sum_x v(x)$. The finite-depth
gap in Section~\ref{sec:rim} concerns propagation \emph{along} the rim.
\item[Joined straight cut.] Two halves give $v^2$ pointwise.
For three colours the gap \emph{down} the cylinder and clustering
on the cut are uniform at odd horizontal periods. At even periods
the axial gap closes and distant cut correlations persist
(Section~\ref{sec:even}).
\item[Joined shifted cut.] For period $(1,m)$, propagation is between
columns. The $m+1$ cut legs have law proportional to $v_l v_r$, the
product of the left and right Perron vectors (Section~\ref{sec:shift}).
\end{description}

\paragraph{An open question.}
We ask whether, for a fixed one-site injective tensor, the two
conditions below together imply a uniform canonical gap on open
squares above the whole kernel. For \emph{every} straight horizontal
period $(L,0)$ require exponential clustering on the joined cut
uniformly in $L$ and, for transfer down the cylinder, require
\[
 \sup_L\max_{j>1}\frac{|\lambda_j(L)|}{\lambda_1(L)}<1 .
\]
This spectral hypothesis imposes no uniform prefactor for norm
convergence of powers of a nonnormal transfer. Our three-colour
example fails both tests along the even subsequence. Replacing the
periods by $(1,m)$ changes the question.

\paragraph{Why the parent gap closes.}
Write $M$ for the number of sites of nonzero colour. On odd
three-colour square tori the high-$M$ phase has mass at least $t^L/6$
while the intermediate region has mass at most $2t^{3L/2}$ for large
$L$. This extra factor of order $t^{L/2}$ survives division by the
variance of a phase indicator. On even tori the intermediate region
still pays a surface cost while the high tail has mass at least $1/6$.
Sections~\ref{sec:packets} and \ref{sec:splice} turn these comparisons
and a path estimate into exponential order for the gap. They give no
dispersion law. Section~\ref{sec:open} treats the full open kernel
and supplies a conditional cut estimate for the local plane test in
Section~\ref{sec:plane}. The critical restriction in
Section~\ref{sec:corner} is an optional illustration.
Section~\ref{sec:checks} describes finite checks.
Appendix~\ref{sec:obstruction} treats projection angles separately.

\section{The local map}\label{sec:map}

Use $q=2$ or $3$ colours, numbered from zero. Let $\tau$ be the
identity for $q=2$ and the exchange of $1,2$ fixing $0$ for $q=3$.
Fix $t=2^{-20}$ throughout. The estimates work for
$0<t\le2^{-20}$. We choose a nonnegative $q\times D$ matrix $B$ with
\[
 V=BB^{\mathsf T},\qquad
 V(s,u)=t+(1-t)\ind_{\{s=u\}},\qquad
 r_s=\sum_x B(s,x),\qquad r_0>r_1=\cdots=r_{q-1}.
\]
Order the four legs left, right, down, up. For a word $x$ on these legs
put
\begin{align*}
 w_s(x)&=B(s,x_l)B(\tau s,x_r)B(s,x_d)B(s,x_u),\\
 W(x)&=\sum_s w_s(x),&
 A\ket{x}&=\sum_s\sqrt{w_s(x)}\,\ket{s,x}.
\end{align*}
The colour and all four labels are physical registers, so the physical
dimension is $qD^4$. Distinct columns are orthogonal with squared norms
$W(x)$. In each construction a full-support row is usable on all four
legs, including after the exchange. Hence $W_{\min}>0$, the rank is
$D^4$, and $\kappa(A)=\sqrt{W_{\max}/W_{\min}}$. Gluing inserts fixed
nonzero vectors before applying a tensor product of injective maps.
This proves injectivity on every patch, in particular rank $D^{4b}$
on a $b\times b$ square. Retaining the colour register will simplify
the trial observable.

\subsection{Two colours at every bond dimension at least two}

Take $f=0$ for $D=2$ and $f=t/4$ otherwise. Set
\[
 d=\sqrt{1-f^2},\qquad b=(t-f^2)/d,\qquad a=\sqrt{d^2-b^2},
 \qquad B=\begin{pmatrix}a&b&F\\0&d&F\end{pmatrix}.
\]
The tail $F$ is empty for $D=2$ and otherwise comprises $D-2$ entries
$f/\sqrt{D-2}$. Multiplication gives the stated Gram matrix and
$a+b>d$ gives the strict end preference. Each extra label is neutral
between the colours and will realise a free spin boundary in a sector
of the open parent.

\subsection{Three colours at every bond dimension at least three}

Use
\[
 B=\begin{pmatrix}
 a&b&b&g&F\\
 c&d&e&0&F\\
 c&e&d&0&F
 \end{pmatrix}.
\]
Omit the fourth column at $D=3$ and the tail at $D\le4$.
Take $b=9t/16$ at $D=3$ and $b=7t/16$ otherwise,
$g=(t/4)\ind_{\{D\ge4\}}$, $f=(t/4)\ind_{\{D\ge5\}}$.
A nonempty $F$ has $D-4$ entries $f/\sqrt{D-4}$. Define
\begin{align*}
 a&=\sqrt{1-2b^2-g^2-f^2},&
 m&=\sqrt{1+t-2f^2-2c^2},\\
 ac+bm+f^2&=t,&
 d&=(m+\sqrt{1-t})/2,\qquad e=(m-\sqrt{1-t})/2 .
\end{align*}
The left side of the scalar equation for $c$ has derivative
$a-2bc/m>0$ on $[0,t]$ and its endpoint values straddle $t$.
There is a unique solution $0<c<t$. The identities
$d+e=m$, $d-e=\sqrt{1-t}$ give the required $V$ by multiplication.
Rationalising the square roots with $c\le t$ gives
\[
 |c-(t-b)|\le3t^2,\quad |e-t/2|\le3t^2,\quad
 |m-1-t/2|\le4t^2,\quad 1-a\le2t^2.
\]
Indeed $c-(t-b)=(1-a)c+b(1-m)-f^2$, and $m-1-t/2$
is obtained by subtracting $(1+t/2)^2$ from $m^2$ and dividing
by $m+1+t/2$. Thus $r_0-r_1$ differs from $3b+g-3t/2$ by at most
$9t^2$ and is positive in either case. At $D\ge4$ we have
$c>\max(b,e)$ and $a>d$. For the second inequality subtract the
squared row norms to obtain
\[
 a^2-d^2=c^2+e^2-2b^2-g^2>0
\]
using $c\ge0.56t$ and $e\ge0.49t$. Consequently column $0$, sorted
in decreasing order, strictly dominates each other sorted column
entry by entry. We use this ordering only for the logarithmic gap.

\section{Classical representation and canonical projectors}\label{sec:classical}

\paragraph{The record law.}
The squared torus norm is a partition function. A basis measurement gives
the colours and matching internal edge labels with probability proportional
to $\prod_v w_{s_v}(x_v)$. Summing a label gives $V(\tau s,u)$ on a
horizontal edge and $V(s,u)$ on a vertical edge. We call $u$ the
prescribed transport of $s$ in case of agreement. The edge weight is one
for agreement and $t$ otherwise. Summing an exterior label gives $r_s$,
also on the right since $r_{\tau s}=r_s$.

On an open region the exterior labels distinguish mutually orthogonal
columns of $\Gamma_R$. Thus $\sigma_R$ is diagonal and is exactly the
law of those labels with the exterior $r$ factors included in the spin
measure. Given the spins, labels on distinct edges and half-edges are
independent. The conditional law on a dangling leg is its $B$ factor
divided by the row sum. On an internal edge it is the product of the
two $B$ factors divided by the corresponding entry of $V$.

This description extends to quantum bulk observables. For disjoint
nonadjacent patches the outside trace fixes identical cut labels in
bra and ket. Conditional on those labels the patches are in a tensor
product of normalised columns of their $\Gamma$ maps. Arbitrary tests
reduce to functions of the cut labels bounded by their operator norms.
For well-separated patches average these functions over the labels
given the spins in the one-site neighbourhoods. Testing all norm-one
operators on one patch gives the corresponding trace-norm comparison.

\paragraph{The parent in the recorded basis.}
Kang \cite[Theorem 2 and \S3.1]{Kang} gives the exterior and mismatch
sectors and the rate-one refresh for positive diagonal filters in a
weak-coupling gap argument. Here the on-site isometry leaves a
diagonal filter $\sqrt{W}$ obtained by summing over a hidden colour.
The refresh dynamics has a bottleneck, and the physical colour record
will give a variational test. We give the reduction for our projectors.

\begin{lemma}[Parent sectors]\label{lem:parent}
On the matching sector inside the on-site images, each fixed exterior
word gives the rate-one single-edge heat-bath form for the measure
\[
 \pi(x)=\frac{1}{Z}\prod_v W(x_v).
\]
There is precisely one zero-energy line per exterior word, and one on a
torus. All sectors outside the matching on-site space cost at least one
on connected patches with at least two sites.
\end{lemma}
\begin{proof}
In the orthonormal on-site basis $A\ket{x}/\sqrt{W(x)}$, fix the six
outer labels of a bond $e$ joining $v,w$, including both half-edges
of any parallel bond. Its projector $P_e$ has rank one in this block.
Its vector has equal internal labels $y$ at the two
ends, with amplitudes proportional to
$\sqrt{W(x_v(y))W(x_w(y))}$. Conjugating by the positive amplitude
$\sqrt{\pi}$ therefore makes $P_e$ conditional expectation over $x_e$.
For a function $f$ on the matching sector the form is
\[
 \ip{f\sqrt\pi}{H_X f\sqrt\pi}
 =\sum_e\E_\pi\Var_\pi(f\mid x_{e^c}).
\]
There is no division by the volume. Exterior labels are conserved,
every internal assignment has positive mass and every refresh is possible.
Only constants have zero form in each sector. The resulting vectors
are the corresponding PEPS columns.

On-site image projections commute with all terms, and outside a site's
image every incident $P_e$ vanishes. Inside the images, the match or
mismatch of each pair of half-edge labels is conserved, and a mismatch
costs at least one. This proves the assertion and the intersection
property $\ker H_X=\ran\Gamma_X$ on the patches in question.
\end{proof}

\section{High-density bond estimates}\label{sec:bonds}

We use the bond expansion of the Potts model
\cite{FK,EdwardsSokal}, keeping the transport. Expand an internal
weight as $t+(1-t)\ind_{\{\text{agreement}\}}$. Call the indicator
term an open bond. At a traced exterior leg divide by $r_0$ and expand
\[
 \rho+(1-\rho)\ind_{\{s=0\}},\qquad \rho=r_1/r_0<1 .
\]
An open exterior bond pins its endpoint to $0$. Given the bonds,
components have independent uniform transported colours. A component
has $q$ choices unless pinned or constrained by a loop of nonidentity
transport. In either exceptional case only $0$ is possible. In particular,
a circuit winding once on a three-colour odd cylinder forces $0$.

Opening an internal bond joins two components or adds a loop constraint.
The number of compatible assignments decreases by a factor at most $q$,
and the zero assignment always remains possible. Consequently,
conditional on the other bonds,
\[
 \Prob(\text{internal bond closed})\le
 \frac{qt}{1-t+qt}\le qt,\qquad
 \Prob(\text{exterior bond open})\ge p=\frac{1-\rho}{q}.
\]
Partial conditioning preserves both bounds. In two independent copies
a bond is \emph{common} if open in both. Revealing a specified list
successively shows that $k$ specified internal edges all fail to be
common with probability at most $(2qt)^k$. The conditional probability
of a common exterior bond is at least $p^2$.

\begin{lemma}[Crossings and pins]\label{lem:cross}
In an $m$ by $n$ rectangle, except with probability
$C(m+1)e^{-cn}$, there are at least $\lfloor n/3\rfloor$ edge-disjoint
common left-to-right crossings. With the same form of error one can
request a crossing pinned in common at each of one or two traced
endpoint sides. In a cylindrical band of circumference $m$ and height
$n$, the same error bounds the absence of a common circuit winding once.
\end{lemma}
\begin{proof}
Give common edges capacity one and other edges capacity zero. By integral
max-flow min-cut and planar duality, a deficient cut gives a simple
top-to-bottom dual path with fewer than $n/3$ common edges. A path of
length $k\ge n-1$ then has at least $k/2$ failed edges for $n\ge3$.
There are at most $4^k$ paths per start and $2^k$ choices of failures.
The geometric sum has ratio $8\sqrt{2qt}<1$. Bounded small heights
are absorbed into $C$. Rotation gives the vertical version.

Choose the paths from the internal bonds alone, before exposing any
exterior pins. In one column take the trivial path at each distinct
site. Otherwise trim each path to the last departure from the left
side and first arrival on the right. These paths have distinct
endpoints on each side since they use distinct inward horizontal
edges. Even after seeing the internal configuration and
earlier pin trials each path succeeds with probability at least $p^4$.
The probability that all fail is at most $(1-p^4)^{\lfloor n/3\rfloor}$.
A fixed zero side requires no trial.

On a cylinder trace the frontier of the dual vertices reachable from
the lower rim by failed edges. Either a failed dual path reaches the
upper rim, or the frontier contains an essential common circuit. A
simple essential circuit has winding number $\pm 1$. The same count
applies to the failed path.
\end{proof}

The constants for traced ends may be small when $t$ is small. The
exponent is independent of the width. This distinction will allow
the end weights themselves to provide the pins.

\section{Transfer gaps and ordinary boundary clustering}\label{sec:boundary}

\subsection{Rows with traced ends and rows on odd cylinders}

Take $m$ sites in a horizontal row $s$. The potential $h(s)$ is
the product of the horizontal weights with either the closing weight
$V(\tau s_m,s_1)$ or the two traced end factors $r_{s_1}r_{\tau s_m}$.
At $m=1$ this gives a loop weight or two factors on the same site,
respectively. At $m=2$ the periodic product counts both bonds.
With $C=B^{\otimes m}$ the virtual transfer on diagonal operators
and its spin representative are
\[
 T=C^{\mathsf T}\diag(h)C,\qquad
 S=\diag(\sqrt h)\,V^{\otimes m}\diag(\sqrt h).
\]
Recorded labels kill off-diagonal inputs. A common full-support row
makes $T$ strictly positive entrywise. The two matrices have the same
nonzero spectrum by reversing the factors. Since $V$ is positive
definite all eigenvalues are nonnegative. If $v$ is the positive unit
Perron vector of $T$, the two-sided cut has probabilities $v(x)^2$.
Joining the two halves multiplies their equal Perron weights. One half
alone, with the remote end summed, gives weights proportional to $v(x)$.

\paragraph{A swap bound.}
Take independent spin samples $s,s'$ and delete the sites at which
both are $0$. In the remaining nearest-neighbour graph interchange the
samples on every connected component meeting the first test support
$U$. This is a weight-preserving involution. The colours on deleted
sites coincide, so every product of two edge weights is unchanged.
The connection event from $U$ to $V'$ in the remaining graph is
invariant. On its complement the product of the two test differences
changes sign. The independent-copy identity for covariance gives
\[
 |\Cov(f_U,g_{V'})|\le
 2\norm{f_U}_\infty\norm{g_{V'}}_\infty\,
 \Prob(U\longleftrightarrow V'\text{ after deletion}).
\]
The bonds are used to bound this probability and need not participate
in the swap.

\paragraph{From covariance to a modulus gap.}
Here and for the other transfer directions use the following argument
at fixed transverse size. For a strictly positive spin transfer $S$
with right Perron vector $u_1$ put
\[
 P(s,u)=\frac{S(s,u)u_1(u)}{\lambda_1 u_1(s)} .
\]
Taking the remote ends to infinity gives its stationary chain $X_n$.
If $Pf=\mu f$, $\mu\ne1$, stationarity gives $\E f=0$ and
\[
 \E[\overline{f(X_0)}f(X_n)]=\mu^n\E |f(X_0)|^2 .
\]
Thus a covariance bound $C_m e^{-cn}\norm f_\infty^2$ gives
$|\mu|\le e^{-c}$ by taking $n$th roots \emph{before} varying $m$.
The norm and prefactor need only be finite at this width. The argument
allows signed or complex eigenvalues and needs no diagonalisation.

For the symmetric $S$ above, the stationary law is $u_1^2$ for unit
$u_1$, and $f=u_2/u_1$ for a second eigenvector gives
$\mu=\lambda_2/\lambda_1$. A common crossing pinned at the ends
separates rows at distance $n$ in the strip. On an odd three-colour
cylinder a common winding circuit does the same. The swap bound and
Lemma~\ref{lem:cross} give $C_m=C(m+1)$, first with remote ends
traced and then in the stationary limit. Consequently
\[
 \sup_m\frac{\lambda_2(T_m)}{\lambda_1(T_m)}\le e^{-c}<1
\]
over all open widths and, for three colours, over odd periodic widths.
Strict positivity handles any exceptional bounded widths.

\subsection{Local separation without a width factor}\label{sec:local}

A prefactor $m$ cannot be used for a uniform local estimate. We give
the separating constructions in the maximum norm, using embedded
boxes in periodic geometries. Changes of a bounded number of lattice
spacings are absorbed in the constants.

\paragraph{Square perimeter.}
Put a boundary site $x$ on the bottom side. For $1\le r<L/10$ use a
common horizontal crossing at heights $r$ to $2r$ spanning
$[x_1-3r,x_1+3r]$ clipped to the square. At each unclipped end take a
vertical crossing at lateral distances $2r$ to $3r$ from $x$, from the
bottom to height $2r$, with a common bottom pin. At a clipped end
require a common pin on the actual lateral side of the square instead.
Planarity makes the crossings intersect. Their union is zero in both
copies and separates $x$ from the exterior of the box of radius $3r$.
All rectangles have bounded aspect ratio, so the failure probability
is $Ce^{-cr}$ even at a corner. The shorter perimeter distance is at
most twice the maximum-norm distance up to endpoint conventions.
For large separation $d$ take $r=\lfloor d/32\rfloor$ and sum over
sites incident to the smaller support. At bounded distances, including
two legs at the same site, use the trivial covariance bound.
The conditional label law of Section~\ref{sec:classical} gives the
claim for $\sigma_R$, since disjoint tests can be replaced by their
diagonals.

\paragraph{Three colours on an odd cylinder or odd square torus.}
For $r\le L/128$ take four common rectangular crossings in the square
annulus of radii $r,2r$ enclosing an interior point. They give a
common circuit. To pin it, connect to similar circuits at scales
$2r,4r,\ldots$ up to $R\in[L/128,L/64]$. Between successive scales
use a vertical crossing of width $r$ and height $5r$ starting inside
the smaller circuit, rescaling at each step. It meets both circuits.
Take a common horizontal winding circuit in a band at heights $3R$
to $5R$ above the centre. A common vertical crossing of width $R$ from
the centre level to height $6R$ joins it to the largest local circuit.
The winding forces zero. The final circumference is at most $128R$,
and the errors at doubled scales sum to $Ce^{-cr}$. This works also
with odd horizontal period and comparable or greater vertical extent.
For vertical cut bonds average a label test over the endpoint spins.
The resulting estimate is uniform on the actual two-sided cut $v^2$.

\paragraph{Interior points with traced sides.}
For a point at distance $d\ge16r$ from the nearest side grow the local
annuli up to a radius in $[d/16,d/8]$, then cross from inside the last
annulus to that side with a common end pin. When $d<16r$, use the
three-sided construction above with its top at heights between $d+r$
and $d+2r$ from that side and its legs in the same lateral intervals
as before, at least $r$ from the point. This works at $r\le L/128$
in a square and on a transverse cut of a strip of width $L$. A union
bound over starting sites gives the asserted support dependence.
In particular the size of the second support need not enter.

\paragraph{Local limits.}
For three colours compare a fixed patch of an odd torus with its copy in a box of radius
$\lfloor L/8\rfloor$ with zero boundary spins. In the common region
form a common circuit enclosing the patch at scale $L/128$. In the
torus connect it to a winding circuit and in the reference sample
connect it to the fixed side by a crossing of comparable scale.
The circuit is zero in both samples except with probability
$Ce^{-cL}$. Swap from the patch only on components missing the boundary
of the common region. The event is invariant and the local weights
agree, so the same error bounds the difference of expectations.
For either colour family, comparing fixed-zero boxes of increasing sizes by the same dyadic
attachments in each box yields a local limit with this rate. Interior
patches of traced squares at distance proportional to $L$ from the
sides have the same limit for the corresponding tensor. The reduction
of Section~\ref{sec:classical} transfers the comparison to all bounded
local quantum tests. We denote the selected plane state by $\omega$.

\subsection{The one-sided circular rim at every circumference}\label{sec:rim}

At circumference $L$ and finite height $H$, tracing the far virtual end
gives an exposed distribution proportional to $T^H\mathbf 1$. In the
spin representation summing the labels for the rim expectation includes
the factor $r$ at the exposed end as well. At fixed $L$ the limit
$H\to\infty$ is
\[
 \sigma_{\rm rim}(x)=\frac{v(x)}{\sum_y v(y)} .
\]
Take $6r<L$ and $H>3r$. The three-sided construction uses a horizontal
interval of length $6r$ and two vertical legs pinned on the rim. There
are no corners and no winding requirement. Passing to the limit gives
$Ce^{-cr}$ uniformly at every $L$, including even $L$. The rim
marginal of an open strip enjoys the same estimate.

For propagation along the rim, leave the horizontal direction open
and transfer between spin columns of height $H$. Put the vertical weights
and the two end factors in the diagonal potential and use
$V(\tau s,u)$ horizontally. The symmetrised matrix is real symmetric
since $V$ commutes with the exchange, though its spectrum may include
negative values. In the infinite horizontal strip the pinned crossings
give $C(H+1)e^{-cn}$ for unit-norm column tests. The fixed-width
argument of Section~\ref{sec:boundary} takes absolute values of
the eigenfunction correlations at fixed $H$, yielding a uniform
modulus gap parallel to the finite-depth rim. Joining
two halves eliminates the spin end preference at the cut, with a
different consequence at even circumference.

\subsection{Logarithmic gaps}\label{sec:logs}

For three colours and $D\ge4$, fix the entire exterior word before
expanding the internal bonds. On a component with $k$ incident labels,
the sum over the transported colours is at most the sum over three
indices of products of the $k$ individually decreasingly sorted
columns. Indeed, expand each column in nonnegative multiples of nested
level-set indicators. The size of each intersection is at most the
smallest individual size, attained by simultaneous alignment.
Column $0$ is invariant under $\tau$ and attains this alignment. On a
forced component only the row-$0$ entries matter. By the strict
comparisons in Section~\ref{sec:map}, some $\alpha<1$ bounds every
ratio of a sorted entry of a competing column to the corresponding
entry of column $0$. Thus, term by term, including components with a
single incident leg,
\[
 \frac{G_R(x,x)}{G_R(0,0)}
 \le\alpha^{\,|\{i:x_i\ne0\}|}.
\]
This gives a unique maximal word and a logarithmic gap at least
$-\log\alpha$. Summing the far end of a half-cylinder merely permits
additional zero pins. The comparison passes to $v$, and squaring gives
a two-sided logarithmic gap at least $-2\log\alpha$ at either parity.
For $q=D=3$ the sorted comparison fails and the logarithmic gap
question remains open here.

For two colours the sorted column $(d,b)$ of label $1$ strictly
dominates $(a,0)$ and every tail column. With the full open word
fixed there are no end pins and transport is trivial. The copies of
column $1$ align, and the same comparison applies with the all-ones
maximiser and its own $\alpha<1$. For a periodic half-cylinder take
a free \emph{spin} end in the distance by contracting the last row
directly without exterior half-edge factors. Perron positivity gives
the same limiting $v$. This choice leaves no pins with the exposed
word fixed, so the comparison applies to $v$ and $v^2$. The preferred
individual word and the typical bulk colour can differ.

\subsection{Straight even cylinders as a control}\label{sec:even}

At even circumference the column transformation $s_i\mapsto\tau^i s_i$
removes the twist everywhere. Use periodic remote ends, then take the
infinite-length limit. There are no pins. Independent uniform component
colours give
\[
 \Cov(\ind_{\{s_v=0\}},\ind_{\{s_w=0\}})
   =\frac{q-1}{q^2}\Prob(v\longleftrightarrow w).
\]
For separation $n$ with circumference a sufficiently large multiple
of $n$, the connection probability is bounded below independently
of $n$. Start with a fixed large radius $r_0$. In one sample, without
pinning, join circuits enclosing the two sites by doubling the scales
to $2n$ and crossing a rectangle that meets both. The failure
probability is at most $Ce^{-cr_0}$. Require also that the edges
within distance $2r_0$ of the two sites be open. To see a positive
joint lower bound, couple the bond law by successive uniforms to
dominate independent edges of open probability $1-qt$. In the latter
law filling the two boxes has fixed positive probability and can
only help the crossing events. For vertical separation the stationary
symmetric transfer bounds the covariance by the variance times
$(\lambda_2/\lambda_1)^n$. Taking $n$ proportional to the circumference
forces that ratio to tend to one.

For the horizontal cut we need a quantitative lower bound. In an
embedded square box of radius $4n$ with both sites within radius $n$,
failure of connection inside the box gives a closed dual circuit
enclosing one marked site or a separating path to the boundary
meeting a segment joining the sites. For a circuit of length $k$ there
are at most $4k\cdot4^k$ rooted walks by starting on a ray from the
site. A boundary-to-boundary separating path costs at least $2n$ steps,
with at most $Cn\,4^k$ possibilities of length $k$. The union bound
with weights $(qt)^k$ is below $1/10$ for large $n$ at our $t$.
On a vertical cut edge, the indicator of label $0$ differs from the
indicator of colour $0$ at its lower site with probability at most
\[
 qt+\max(1-a^2,c^2),
\]
by first conditioning on agreement, taking $c=0$ for two colours.
Replacing two indicators changes the covariance by at most four
times this error. The cut covariance therefore stays positive.
In particular a uniform logarithmic gap alone is compatible with
long-range cut correlations.

\section{A surface-order bottleneck}\label{sec:surface}

Write $N=L^2$ and $M=\sum_v\ind_{\{s_v\ne0\}}$ on a square torus.
For three colours and sufficiently large $L$ we shall prove
\begin{equation}\label{eq:middle}
 \Prob(N/3\le M\le2N/3)\le 2t^{3L/2},
\end{equation}
\begin{equation}\label{eq:tails}
 \Prob(M\le0.4N)\ge 1/4,\qquad
 \Prob(M\ge0.6N)\ge t^L/6 .
\end{equation}
At even $L$ the $t^L$ in \eqref{eq:tails} can be replaced by one.
For two colours \eqref{eq:middle} holds and both tails have probability
at least $1/3$. On the odd three-colour torus the ratio of the
middle bound to the high-tail lower bound is $12t^{L/2}$. An
unspecified exponential rate in \eqref{eq:middle} would not suffice.

\subsection{Many small contours and the cost of a balanced cut}

\paragraph{Selection and exponential moments.}
Colour the nonzero sites black. The dual edge boundary is even.
Fix an ordering to choose one decomposition into edge-disjoint simple
cycles, splitting repeated visits. Transport preserves zero,
hence every crossed edge is closed. Any specified edge-disjoint family
of total length $k$ costs at most $(3t)^k$ by Section~\ref{sec:bonds}.

A short cycle has length $k<L/10$. It lifts to a planar polygon with
at most $k^2/16$ sites inside, since the sum of the horizontal and
vertical spans is at most $k/2$. Let $A$ be the sum of these interior
areas and $J$ the total length of all other cycles in a chosen
decomposition $\mathcal D$. At most $L^2 4^k$ candidate cycles have
length $k$. For nonnegative costs $u(C)$,
\[
 \E\exp\!\left(\sum_{C\in\mathcal D}u(C)\right)
 \le \exp\!\left(\sum_{C\ {\rm candidate}}
        (3t)^{|C|}\big(e^{u(C)}-1\big)\right).
\]
To prove this, expand the product of $1+(e^{u(C)}-1)$ over present
cycles. Joint occurrences with shared edges vanish. Bound the other
joint probabilities by the closed-edge estimate and enlarge the sum
to all subsets, using $1+x\le e^x$. This proof uses only the bound on
specified closed edges and disjointness within the chosen family.
It applies also to a selection made after observing the configuration,
to arcs in an open square, and under conditioning that preserves the
closed-edge bound.

Set $\lambda=32\log(1/t)/L$. For short cycles
$\lambda k^2/16\le(k/5)\log(1/t)$. From $e^x-1\le xe^x$ for $x\ge0$,
\[
 \log\E e^{\lambda A}
 \le\lambda L^2\sum_{k\ge4}\frac{k^2}{16}(12t^{4/5})^k
 \le\frac{\lambda L^2}{1000}.
\]
Here $12t^{4/5}\le12/65536$ and a geometric series bounds the sum.
Thus $\Prob(A\ge N/12)\le t^{2L}$. On long cycles use cost
$\frac34\log(1/t)$ per edge. Since $12t^{1/4}\le3/8$,
\[
 \log\E t^{-3J/4}\le L^2\sum_{k\ge L/10}(12t^{1/4})^k=o(1),
 \qquad
 \Prob(J\ge2L)\le e^{o(1)}t^{3L/2}.
\]

\paragraph{The torus cut.}
On the middle event with $A<N/12$, toggle the short interiors modulo
two. Each class then has at least $N/4$ sites and the remaining
boundary has exactly $J$ edges. Such a cut costs at least $2L$ edges.
If every row or every column is mixed, count two transitions on
each. Otherwise a constant row and a constant column have the same
colour. The other colour is confined to $m$ mixed rows and $n$ mixed
columns with $mn\ge N/4$. The size is at least $2(m+n)\ge2L$.
Combining the two probability bounds proves \eqref{eq:middle}.

\subsection{The two tails and phase selection}\label{sec:selection}

Remove the $L$ edges crossing one vertical seam. The twist can then be
removed by columns. Colour symmetry gives $\E M=2N/3$ in this cut
system, so $\Prob(M\ge0.6N)\ge1/6$ using $M\le N$. Restoring the
seam multiplies a weight by a factor in $[t^L,1]$. This proves the
high-tail estimate in \eqref{eq:tails}. At even width no deletion is
needed. For the other tail give every component an independent uniform
dummy colour, including forced components. By symmetry the probability
that the dummy zero class has size at least $N/3$ is at least $1/3$,
since some class is largest. Replacing forced colours by zero only
increases that size. Subtract \eqref{eq:middle} to obtain the claimed
low tail. With two colours use symmetry and \eqref{eq:middle} directly.

For three colours at odd $L$, the high tail also has an upper bound
$Ce^{-cL}$. Except with this error there are open winding circuits
in both directions in bands of width at least $L/4$. The circuits
intersect and their common component $K$ is forced to zero by the
horizontal circuit. Every simple dual cycle bounding $K$ misses both
circuits and is contractible, as any nonzero winding class intersects
at least one basic class. The connected set $K$ contains essential
circuits and lies outside each of the resulting disks. Every site
outside $K$ lies in at least one such disk by counting boundary
crossings modulo two. The probability of a closed dual cycle of length
at least $L/10$ is at most $L^2\sum_{k\ge L/10}(12t)^k$.
For the other cycles the short-area bound applies since the edge
boundary of a bond component consists of closed edges. Hence
$|K|>11N/12$ except with exponentially small probability. In particular
$M\ge0.6N$ is exponentially rare. For a norm-one observable a coherent
cross term with that tail is bounded by twice the square root of its
probability. This conclusion concerns the selected periodic vectors.
An open parent can have other zero-energy vectors.

\section{Low-energy packets and their local constraints}\label{sec:packets}

For the normalised torus PEPS $\Psi$ and a bounded real function $F$
of the physical colours with positive variance, set
\[
 \Phi=\frac{(F-\E F)\Psi}{\sqrt{\Var F}} .
\]
This is a unit vector orthogonal to $\Psi$. For every function
$F_{\rm out}$ of the sites outside the pair $e$,
\begin{equation}\label{eq:erase}
 h_eF_{\rm out}\Psi=0,\qquad
 \norm{h_e F\Psi}^2\le\E |F-F_{\rm out}|^2 .
\end{equation}
Indeed $F_{\rm out}$ commutes with $h_e$, which annihilates $\Psi$
and is a contraction. This two-site erasure uses only the local
ground constraint. It applies also to a fixed open word and to the
plane cyclic vector. The colour multiplier need not preserve the
on-site images. In each application one must still check orthogonality
to the entire kernel.

Take $F=\ind_{\{M\ge k\}}$ with $k=\lceil N/2\rceil$, and define
$F_{\rm out}$ by ignoring the two endpoints. Erasure can change the
indicator only at $M=k,k+1$. We use the slightly larger four-level
shell $k-2\le M\le k+1$.
With $u=\Prob(M\ge k)$ the variational principle gives the exact
finite-size bound
\begin{equation}\label{eq:upper}
 \gap(H_L)\le
 \frac{2N\,\Prob(k-2\le M\le k+1)}{u(1-u)} .
\end{equation}
For large $L$ the shell is inside \eqref{eq:middle}. On odd
three-colour tori \eqref{eq:tails} gives $u(1-u)\ge t^L/24$,
so the bound is at most $96L^2t^{L/2}$. In the untwisted case
$u(1-u)\ge1/24$ gives $O(L^2t^{3L/2})$. Both are $o(L^{-2})$.
For a fixed bounded translated parent patch annihilating the PEPS
one can enlarge the shell by its number of sites, with the fixed
operator norm in the form bound. This bounds the trial energy.
For the usual larger canonical patches covering all nearest-neighbour
edges the periodic kernel remains a line by the intersection property,
so the gap bound follows as well.

For smooth packets choose a fixed smooth function with values in
$[0,1]$, zero below $0.46$ and one above $0.54$, and apply it to
\[
 \frac1N\sum_v a_v\ind_{\{s_v\ne0\}},\qquad
 0\le a_v\le1,\qquad \sum_v(1-a_v)\le N/32 .
\]
One may set the weights to zero on a prescribed patch $R$ and taper
near its boundary within that budget. The events in \eqref{eq:tails}
lie on opposite plateaux. By the two-copy variance formula the variance
is at least the product of their probabilities. Erase the endpoints in
\eqref{eq:erase}. For large $L$ a change requires the middle event in
\eqref{eq:middle}, giving the same exponential upper bound.
Since $F$ acts outside $R$, the packet is exactly in
$\ran\Gamma_R$ tensored with the outside space. It satisfies every
term supported where the weights vanish.

No orthogonal packet can belong to all translated local ranges at
once, since their intersection is the periodic zero-energy line.
The variational principle produces positive eigenvalues tending to
zero. It neither identifies a trial vector as an eigenvector nor
requires free propagation of a restricted critical block.

\section{A matching exponential lower bound}\label{sec:splice}

Put $R_0=W_{\max}/W_{\min}$ and $m=2L^2$. On a square torus we claim
\begin{equation}\label{eq:lower}
 \gap(H_L)\ge\frac{1}{mD R_0^{6L+2}} .
\end{equation}
Work in the matching sector of Lemma~\ref{lem:parent}. Order sites by
rows increasing upwards, processing at each site first its right
and then its up edge. Join configurations $x,y$ by replacing $x$ by
$y$ in this order. At a given position let $z$ be the configuration
just before the update and $z'$ the complementary splice. Together
they recover $x,y$ at that position. Vertex factors with all incident
edges on the same side of the splice cancel. Only the first, current
and next rows can have mixed incidence, at most $3L$ vertices. Thus
\[
 \pi(x)\pi(y)\le R_0^{6L}\pi(z)\pi(z').
\]
The conditional probability of the required refresh is at least
$1/(DR_0^2)$, since only two site weights change.

In $\Var_\pi f=\frac12\sum_{x,y}\pi(x)\pi(y)|f(x)-f(y)|^2$ telescope
along the path and apply Cauchy--Schwarz with at most $m$ steps. For a
given directed transition at its position the encoding by $z'$ is
injective, so the complementary probabilities sum to at most one.
Inserting the refresh lower bound yields
\[
 \Var_\pi f\le mD R_0^{6L+2}
    \sum_e \E_\pi\Var_\pi(f\mid x_{e^c}).
\]
All other sectors cost at least one. This proves \eqref{eq:lower},
and with \eqref{eq:upper} gives $\exp[-\Theta(L)]$ for the actual
torus gap. Omitting missing edges leaves the same row count and gives
\eqref{eq:lower} in every fixed open exterior sector.

\begingroup
\renewcommand{\thesection}{7A}
\renewcommand{\theHsection}{7A}
\section{Periodic cylinders with a one-site shift}\label{sec:shift}

Use the same three-colour tensor and the period vector $v=(1,m)$,
$m\ge3$. In representatives $0\le y<m$ the upward neighbour of
$(x,m-1)$ is $(x-1,0)$. Each column contains $m$ sites. A cut between
successive columns crosses $m$ horizontal bonds and one shifted bond,
giving precisely $m+1$ legs. Thus every integer cut length from four
onwards occurs. Translations act transitively, preserving every
oriented tensor and parent term. Transport along $v$ is $\tau$ for
every $m$, without a defect tensor or a virtual insertion at the join.
The quotient differs from the one of period $(0,m)$.

\subsection{Axial transfer and the two-sided cut}

For a spin column $s=(s_0,\ldots,s_{m-1})$, let
$h(s)=\prod_{j=0}^{m-2} V(s_j,s_{j+1})$. On words $x$ of length $m+1$
define
\begin{align*}
 C_l(s,x)&=B(s_{m-1},x_m)\prod_{j<m}B(s_j,x_j),\\
 C_r(s,x)&=B(s_0,x_m)\prod_{j<m}B(\tau s_j,x_j).
\end{align*}
The positive entrywise transfer $T=C_l^{\mathsf T}\diag(h)C_r$ has the
same nonzero spectrum as $S=\diag(h)C_r C_l^{\mathsf T}$, with
\[
 S(s,u)=h(s)V(s_0,u_{m-1})\prod_{j<m}V(\tau s_j,u_j).
\]
The extra factor $V(s_0,u_{m-1})$ joins the bottom of the first
column to the top of the next. This transfer need not be symmetric.
We use the complex eigenfunction identity of
Section~\ref{sec:boundary} at fixed $m$.

On the covering plane the axial coordinate $a=x-y/m$ descends to the
cylinder. It changes by at most one in a primal or dual step, and
lies between $x-1$ and $x$ on the column represented by $x$.
For columns $n$ apart take a band of axial levels a bounded distance
inside them. Its rims may follow dual cuts between columns, each of
$m+1$ edges. In the absence of a common winding circuit the frontier
argument of Lemma~\ref{lem:cross} gives a failed dual path joining
these rims. Its length is at least $n-O(1)$ by the axial coordinate,
so the walk count gives probability at most $C(m+1)e^{-cn}$.
A common winding circuit forces both samples to zero on it.
The swap estimate and $n$th roots therefore give a modulus gap uniform
in $m$.

For cut legs of cyclic separation $d$, projection to $y$ modulo $m$
gives lattice separation at least $d-2$ between their endpoint sets.
Use the embedded annuli of Section~\ref{sec:local} up to
$R\in[m/128,m/64]$. Pin the last circuit by a winding circuit at
relative axial levels $3R$ to $5R$. A horizontal crossing of transverse
width $R$ starting inside the last local circuit and reaching $7R$
to the right has axial displacement greater than $6R$ and meets the
band circuit. The boxes at this scale embed and the last failure
probability is at most $Ce^{-cR}$. Summing over scales gives exponential
clustering of the actual joined word law
\[
 \Prob(x)=\frac{v_l(x)v_r(x)}{\sum_y v_l(y)v_r(y)}
\]
for left and right Perron vectors $v_l,v_r$ of $T$. At $D\ge4$ the
sorted-column comparison of Section~\ref{sec:logs} applies separately
to the two exposed ends. The logarithmic gap is at least $-2\log\alpha$.

\subsection{The matching tori}

Close also by $w=(\ell,0)$, where $\ell=2\lfloor m/2\rfloor$.
There are $N=m\ell$ sites and $2N$ edges, with nontrivial transport
only along $v$ among these generators. For $m=3$ we have $\ell=2$,
so each horizontal pair carries two separate single-bond terms.
The estimates below are asymptotic in $m$. Removing the $\ell$ shifted
edges leaves a flat strip with even horizontal period $\ell$.
Restoring them changes the probability comparison by at most
$t^{-\ell}$, hence $\Prob(M\ge0.6N)\ge t^\ell/6$.
Once the middle estimate below is proved, the dummy-colour argument
of Section~\ref{sec:selection} gives the same low-tail lower bound.

\paragraph{The shifted cut.}
Use the contour moments of Section~\ref{sec:surface} with threshold
$\ell/10$, $\lambda=32\log(1/t)/\ell$, and $N$ in the area and
counting factors. Since $\ell^2\le N\le2\ell^2$, the short-area
failure is at most $t^{2\ell}$ and the long-cycle moment has logarithm
$o(1)$. To check the cut estimate, every noncontractible simple cycle
has length at least $\ell$. Its lifted displacement is a combination
of $v,w$, and nonzero vertical displacement has magnitude at least $m$.
A binary boundary is null in homology modulo two. If it has an
essential simple cycle, it has at least two, because a simple essential
torus curve represents a primitive class and hence is nonzero modulo
two. Otherwise each length-$k$ cycle bounds a disk with at most
$k^2/16$ sites by lifting. The symmetric difference of these disks
is the binary set or its complement, since their edge boundaries
agree. If both classes have size at least $N/4$, the squared lengths
sum to at least $4N$, so the total length is at least $2\ell$.
After toggling the short interiors this proves
\eqref{eq:middle} with exponent $3\ell/2$.

For the large pinned component take a band of axial width $\ell/4$
for a circuit along $v$ and a band in $y$ modulo $m$ of width $m/4$
for a circuit along $w$. These intersect and force zero. The long-cycle
and short-area bounds then give exponentially small probability of the
competing phase as in Section~\ref{sec:selection}. Embedded local tests
converge to the same selected state by Section~\ref{sec:local}.

Equation~\eqref{eq:upper} now gives $O(Nt^{\ell/2})$. The shifted
top edges of the splice still meet only the last and first rows,
so there are at most $3\ell$ mixed vertices. The lower bound becomes
$1/(2ND R_0^{6\ell+2})$. Thus the gap is $\exp[-\Theta(m)]$ at every
sufficiently large $m$, and the smooth packets of
Section~\ref{sec:packets} satisfy the same local constraints. This
all-width statement uses one fixed global shift convention.
Section~\ref{sec:even} still applies to straight even circumferences.
\endgroup
\setcounter{section}{7}

\section{Open squares and their full zero-energy spaces}\label{sec:open}

\subsection{A free spin sector}

For two colours at $D\ge3$ or three at $D\ge5$, put the same neutral
tail label on every exterior leg. This selects an invariant sector of
the unmodified open Hamiltonian. Removing the horizontal exchange by
columns gives the free $q$-colour Potts measure in this sector. Its
kernel is one-dimensional. Centring the packet there makes it
orthogonal to all open zero-energy vectors, also those in other words.

\paragraph{A cut estimate conditional on the outside bonds.}
Let $E_Q$ be the internal edges of any $L\times L$ square $Q$,
$N=L^2$. Let $\mathcal B_Q$ be the event that some binary partition
of $Q$ into classes of size at least $N/3$ has every edge between
the classes closed. Let $\mathcal F_{\rm out}$ be generated by the bonds outside
$E_Q$, including bonds leaving $Q$. Then
\[
 \Prob(\mathcal B_Q\mid\mathcal F_{\rm out})\le Ce^{-cL}
 \quad\text{almost surely}.
\]
This requires only the conditional closed-edge estimate of
Section~\ref{sec:bonds} for edges in $E_Q$. The event depends solely
on those bonds. In particular, $N/3\le M\le2N/3$ in $Q$ implies
$\mathcal B_Q$ by separating zero from nonzero colours.

Represent the sites by unit cells and end boundary dual edges at
distinct points on the outer perimeter. Decompose the cut into
edge-disjoint cycles and arcs ending on the perimeter. A piece of
length $k<L/10$ is a cycle or an arc ending on the same or two adjacent
sides. Close each short arc along those sides through their common
corner if necessary. Each short piece can be removed by toggling a cap
of at most $4k^2$ cells. There are at most $8L^2 4^k$ candidate
pieces of length $k$. Conditional on the outside bonds, a specified
edge-disjoint family costs at most $(3t)$ to the power of its total
length. Select one cut and its decomposition deterministically when
possible and the empty family otherwise. The moment expansion of
Section~\ref{sec:surface} applies under that same conditioning.
All expectations in the next estimate are conditional.

With $A$ now the total short-cap area and $\lambda=\log(1/t)/L$,
use $\lambda\,4k^2\le(2k/5)\log(1/t)$ to find
\[
 \log\E e^{\lambda A}
 \le \lambda L^2\cdot32\sum_{k\ge2} k^2(12t^{3/5})^k
 < \lambda L^2/24 .
\]
There is no one-edge boundary arc for $L\ge2$, and
$12t^{3/5}\le12/4096$. For $A<N/12$ the remaining classes each have
at least $N/4$ cells. Each mixed row and column now contributes at
least one edge. The constant-row argument yields at least $L$ edges.
For the total long length $J$ the estimate on $\log\E t^{-3J/4}$
changes only by a constant prefactor. Markov's inequality bounds the
two tails $A\ge N/12$ and $J\ge L$ by $t^{L/24}$ and
$e^{o(1)}t^{3L/4}$, respectively. This proves the conditional estimate.

\paragraph{Application to the neutral word.}
Removing the conditioning gives the required middle bound. Symmetry
gives two tails bounded away from zero as in
Section~\ref{sec:selection}. Applying \eqref{eq:erase} in the selected
sector yields the exponential upper bound. Equation~\eqref{eq:lower}
with the open ordering holds uniformly over the exterior sectors.

\subsection{A finite-size inequality for every bond dimension}

For all the tensors, including $D=2$, the closing torus gap implies
an $O(n^{-2})$ upper bound for every large open $n\times n$ square
without a neutral-label hypothesis. This is a finite-size criterion
of Knabe type \cite{Knabe}. In dimension two the inverse-square
threshold already follows from Lemm and Xiang
\cite[Theorem 2.2 and (2.2)--(2.3)]{LemmXiang}, with $n-1$ bonds
along a side of $n$ sites. Here the model supplies the closing
periodic gap. We give a midpoint proof to track both edge orientations
and the whole local kernel.

Take a square torus of side $L>4n$. Write $H_x$ for the unweighted
sum on the open square at $x$ and $A_x$ for the sum with edge weights
$w_x(e)$ as follows. At each edge midpoint take the product of two
copies of a fixed nonnegative Lipschitz function of the scaled
coordinates in $[0,1]$, zero at the endpoints and positive inside,
for example $z(1-z)$. Give extreme sites coordinates $0,1$ and
extend by zero outside. Let $s,Q$ be the sum and the sum of squares
of horizontal edge weights on one square and $m_0=n(n-1)$.
Diagonal reflection gives the same sums vertically. Then
$s\asymp n^2$, $Q\le Cn^2$, and for each edge $e$,
\[
 \sum_x w_x(e)=s,\qquad \sum_x w_x(e)^2=Q .
\]
The dot product of any two translated weight lists is at most $Q$.
For adjacent edges its deficit from $Q$ is half the squared distance
of the lists, bounded uniformly in $n$. Indeed the Lipschitz extension
bounds each difference by $O(1/n)$ for bounded midpoint displacement
and at most $Cn^2$ translates meet either edge. In the expansion of
the squares disjoint projectors commute and their products are
positive. For adjacent edges
$h_eh_f+h_fh_e\ge-h_e-h_f$ by positivity of $(h_e+h_f)^2$.
The degree is bounded, so with $H$ the torus Hamiltonian,
\[
 \sum_x A_x^2\le QH^2+CH .
\]

Let $\gamma_n$ be the open gap and $E$ the first positive torus energy.
In a unit $E$-eigenvector, remove the projection onto $\ker H_x$ and
use Cauchy--Schwarz to get
\[
 \langle A_x\rangle^2\le\langle A_x^2\rangle
                      \langle H_x\rangle/\gamma_n .
\]
Indeed $A_x$ vanishes on that kernel even where some weights are zero.
Since $\sum_x A_x=sH$ and $\sum_x H_x=m_0H$, a second application of
Cauchy--Schwarz gives
\[
 s^2E^2\le(QE^2+CE)m_0 E/\gamma_n,\qquad
 \gamma_n\le\frac{m_0}{s^2}(QE+C).
\]
Send $L$ to infinity at fixed $n$ using \eqref{eq:upper}. This yields
$\gamma_n\le C'/n^2$ above the full degenerate kernel.
For $(q,D)=(2,2),(3,3),(3,4)$ there is no neutral column.
Between this upper bound and the exponential lower bound from
Section~\ref{sec:splice}, the exact open rate remains undetermined.

For the plane result one can now go directly to
Section~\ref{sec:plane}. The next two sections explain what a rare
conditioning can reveal and what a restricted critical contraction
leaves undetermined.

\section{A rare conditional boundary}\label{sec:rare}

Take the two-colour tensor with a neutral label $j$. Mark exterior
legs on opposite sides of a square near the midpoints, incident at
$v,w$. Fix all other exterior labels to $j$ and let $G_{ab}$ be the
resulting diagonal Gram entry with labels $a,b$ on the marked legs.
A neutral label leaves the free spin measure, whereas label $0$
inserts $B(0,0)\ind_{\{s=0\}}$. Cancelling the scalar factors and
colouring the free bond components yields
\[
 \frac{G_{00}G_{jj}}{G_{0j}G_{j0}}
 =\frac{\Prob_{\rm free}(s_v=s_w=0)}
        {\Prob_{\rm free}(s_v=0)\Prob_{\rm free}(s_w=0)}
 =1+\Prob_{\rm free}(v\longleftrightarrow w).
\]
The last probability is bounded away from zero. A separating dual
curve in the free square is a cycle enclosing a marked site or an arc
with perimeter endpoints separating the marked positions. For
$k<L/4$ such an arc has a perimeter endpoint within $2k$ of a marked
site, since the short closure lies on one or two adjacent sides.
The endpoint or ray count gives at most $64k\,4^k$ short curves of
length $k$ and $8L^2 4^k$ suffices for long ones. Each costs at most
$(2t)^k$. The short sum is below $1/10$ and the long sum tends to
zero.

The logarithm of the ratio is a mixed difference at distant legs with
the rest fixed. It cannot decay uniformly to zero. In any interaction
expansion of the diagonal boundary Hamiltonian $-\log\sigma_R$ its
absolute value is bounded by four times the sum of the sup norms of
terms meeting both legs. All other terms cancel. For an operator
expansion the same necessity follows by taking diagonal entries and
using operator norms. Yet, conditional on the colours, each specified
$j$ occurs independently with probability at most
$B(0,j)/\min_s r_s<1$. The probability of the conditioning is
therefore at most $[B(0,j)/\min_s r_s]^{4L-2}$. Replacing the minimum
by the maximum gives a positive lower bound of the same exponential
order in the perimeter. The persistent mixed difference is thus
compatible with the unconditional bounds of Section~\ref{sec:boundary}.
This rare-conditioning mechanism parallels~\cite{Liu} (and, under its
local lift and diagonalisation hypotheses, the boundary-logarithm
obstruction of~\cite{Kuang}), while our unconditional bounds in
Section~\ref{sec:boundary} and canonical parent-gap closure in
Sections~\ref{sec:open} and~\ref{sec:plane} proceed directly under
traced ends without relying on boundary-Hamiltonian locality.

\section{An exactly critical virtual corner}\label{sec:corner}

This optional example has a literal direct sum at zero coupling
and the same exact Potts marginal at a fixed injective coupling.
It distinguishes the criticality of a restricted contraction from
the bottleneck of the full parent.

\subsection{The coupled tensor}

Take $D=7$. The first five labels span $U$ and the last two span
$\mathcal C$. Put
\[
 u=\sqrt2-1,\qquad z=t/128,\qquad w=t^2,\qquad
 P=\frac{\sqrt{1+u}+\sqrt{1-u}}2,\qquad
 Q=\frac{\sqrt{1+u}-\sqrt{1-u}}2.
\]
Then $P^2+Q^2=1$ and $2PQ=u$. With $b=7t/16$ and $g=f=t/4$ take
\[
 B=\begin{pmatrix}
 a&b&b&g&f&0&0\\
 c&d&e&w&f&zP&zQ\\
 c&e&d&w&f&zQ&zP
 \end{pmatrix}.
\]
Use $a$ as in Section~\ref{sec:map} and the positive roots in
\begin{align*}
 m^2&=1+t-2(c^2+w^2+f^2)-(1+u)z^2,&
 n^2&=1-t-(1-u)z^2,\\
 ac+bm+gw+f^2&=t,&
 d&=(m+n)/2,\quad e=(m-n)/2 .
\end{align*}
The scalar left side again increases from below to above $t$ on
$[0,t]$. Multiplication gives exactly $V$. The same rationalisation
as before gives $|c-9t/16|\le4t^2$ and $|e-t/2|\le4t^2$. Hence
$c>\max(e,b)$, $a>d$ by comparison of squared row norms, and
\[
 r_0-r_1\ge t/16-z\sqrt{1+u}-12t^2>0.
\]
Column $0$ still dominates after sorting. Both active rows have full
support and exchange under $\tau$, so $W$ is positive even on tuples
using the fourth and last labels together. The transfer has positive
entries. All the three-colour conclusions hold for this coupled
tensor, including the neutral-label argument with the fifth label.

Let $A_{\rm dom}$ and $A_{\rm crit}$ be the restrictions to four $U$
and four $\mathcal C$ legs respectively, extended by zero on other
words. Divide the remaining mixed columns by $\sqrt z$ to define
$M_{\rm mix}$, zero on the pure words. These columns are uniformly
bounded since some factor of $w_s$ is at most $z$. Thus
\[
 A(\eta)=A_{\rm dom}+A_{\rm crit}+\eta M_{\rm mix}
\]
is a direct sum at $\eta=0$ and precisely the preceding injective
tensor at the fixed $\eta=\sqrt z>0$. There is no exchange of
zero-coupling and thermodynamic limits.

\subsection{The critical contraction}

With all legs in $\mathcal C$ only colours $1,2$ remain. Removing the
horizontal exchange on the plane gives weights $z^2$ for agreement
and $z^2u$ for disagreement. In the Ising convention
$\exp(K s_i s_j)$, $s_i=\pm 1$, this gives
$e^{-2K}=\sqrt2-1$, the square-lattice critical point. For example,
the critical diagonal correlation of the untwisted spins
\cite{McCoyWu} has the product formula
\cite[\S3.3, (23)--(24)]{McCoyMaillard}
\[
 \left(\frac2\pi\right)^n
 \prod_{1\le j<n}\left(1-\frac{1}{4j^2}\right)^{j-n}.
\]
Its order is $n^{-1/4}$. Indeed the sine product
$\prod_{j\ge1}(1-1/(4j^2))=2/\pi$ cancels the linear term in the
logarithm up to a bounded tail, and the remaining harmonic sum is
$-\frac14\log n+O(1)$. The parent estimates are independent of this
classical formula.

On a periodic row of width $L$, the row-sum bound on the spin
transfer gives critical radius at most $(2z^4)^L$, while the all-zero
spin diagonal gives dominant radius at least one. On a square torus
the critical-only weight relative to the all-zero contribution is at
most $(2z^4)^N$. These are estimates with unnormalised bonds.

\subsection{The dominant contraction}

Deleting the last two columns subtracts $z^2$ from each active
diagonal of $V$ and $uz^2$ from the two active off-diagonals. Write
$\delta$ for transported agreement and $b_i=\ind_{\{s_i=0\}}$.
The reduced edge weight is
\[
 (t-uz^2)+[1-t-(1-u)z^2]\delta
       +uz^2(b_i+b_j)+(1-2u)z^2b_i b_j .
\]
All coefficients are positive. Count the plain and the last, pinned,
agreements as open. Given the other edge types the probability of a
non-open edge is at most
\[
 \frac{3(t+uz^2)}{1-t-(1-u)z^2}<4t ,
\]
since plain agreement retains at least a third of all assignments.
Given an open edge, its probability of being pinned is at least
$\beta=(1-2u)z^2/3$. At least a third of the agreeing assignments
have colour zero there and the two open coefficients sum to at most
one. Both estimates persist under partial conditioning. Traced free
ends still favour zero, since deleting the last two columns only
reduces the active row sums.

In two samples a common-open path of length $k$ chosen using just the
open indicators misses a simultaneous pinned edge with probability
at most $(1-\beta^2)^k$. Thus the annulus argument works already at
its smallest scale. For transfer decay use many edge-disjoint common
crossings or winding circuits. In the periodic case give dual edges
length one across common edges and zero otherwise. Unless a dual
bottom-to-top path has cost less than $\lfloor n/3\rfloor$, there
are at least $\lfloor n/3\rfloor$ edge-disjoint common winding circuits.
Indeed the frontiers of successive integer sublevel sets of dual
distance separate the rims, each containing such a circuit.
A frontier uses only primal edges across a step to the next level,
so distinct levels use disjoint edges. The exceptional path count is
that of Lemma~\ref{lem:cross} with $8t$ in place of $2qt$. Successive
pin trials on the chosen circuits therefore fail collectively with
probability exponentially small in the band height. The swap argument
gives a uniform transfer gap of this isolated dominant contraction at
all widths. At free outer sides the pinned crossings of
Section~\ref{sec:boundary} apply as well.

After coupling, $\mathcal C$ ceases to be an invariant transfer block.
The isolated radius does not identify a subleading eigenvalue of the
coupled transfer. Section~\ref{sec:boundary} proves the odd-cylinder
bound independently. The all-critical restriction costs a volume
factor $(2z^4)^N$ in the upper bound. The high-$M$ event in the
coupled model allows all labels to fluctuate. On odd straight square
tori and matching shifted tori its probability is exponentially small
in linear size, with respective lower bounds $t^L/6$ and $t^\ell/6$
by Sections~\ref{sec:selection} and \ref{sec:shift}. On even straight
square tori it is at least $1/6$. The surface penalty for
\emph{intermediate} $M$ holds on both parities.
Appendix~\ref{sec:obstruction} also bounds the energy of literal
confinement to a proper virtual sector.

\section{Gaplessness within the selected infinite-plane phase}\label{sec:plane}

The finite torus can detect a global phase and the open parent allows
atypical exterior words. Here we work entirely with local excitations
of the state $\omega$ constructed in Section~\ref{sec:local}, for
either colour family. Centring a local function removes its component
along the cyclic vector. We first show that this removes the entire
zero space in this representation.

Let $\Omega$ be its cyclic vector in the Gelfand--Naimark--Segal
representation. Suppress the representation map on local operators.
Since $h_e\Omega=0$, on local vectors $\xi$ only edges meeting the
support contribute to the energy form
\[
 \mathcal E(\xi)=\sum_e\norm{h_e\xi}^2.
\]
On the domain of vectors for which this sum is finite, the form is
closed. Indeed the map
$\xi\mapsto(h_e\xi)_e$ into the Hilbert direct sum is closed by
boundedness of each coordinate and completeness. One can equally
use the closure from local vectors.

\subsection{The zero space is a line}

Fix a local test $O$ with $\omega(O)=0$ and let $P_R$ project onto
the local zero-energy range on a square of radius $R$ centred at
the test. Let $g_R(x)$ be the expectation of $O$ in the normalised
column $\Gamma_R\ket{x}$ for the exterior word $x$. Compression of
$O$ to this range is diagonal in the normalised columns. Distinct
exterior labels are physically recorded at boundary sites untouched
by $O$. As $P_R\Omega=\Omega$, we have
\[
 P_R O\Omega=g_R(X)\Omega,\qquad
 \norm{P_R O\Omega}^2=\omega(g_R(X)^\dagger O),\qquad
 |g_R|\le\norm O ,
\]
where $X$ denotes the physical registers of the exterior half-edge
labels on this square.

The right side is a connected correlation with a bounded function of
the distant cut. It is at most $C_Oe^{-cR}$ in absolute value,
independently of the length of that cut. First work on a much larger
odd torus for three colours or a traced square for either model.
Given the spin field, average the label function on its own cut and
the interior test on a separate small cut. A common pinned circuit
in the annulus with radii $R/4,R/2$ separates the inner test from the
\emph{entire} distant support. The dyadic attachment and swap bound of
Section~\ref{sec:local} is uniform over such functions of bounded
norm. Now pass to the selected limit at fixed $R$.

Every zero-energy vector is fixed by all $P_R$ by the finite-volume
intersection property. Its inner product with $O\Omega$ is thus zero
by the limit just proved. Centred local vectors are dense in
$\Omega^\perp$, so the kernel is exactly the line spanned by $\Omega$.
The conclusion concerns this selected representation alone.

\subsection{The local droplet test}

We adapt the Yau test as presented by Bodineau and Martinelli
\cite[\S4, (4.12), and \S5]{BM}. Exponential weighting of block
phase indicators makes the variance comparable to the second
moment. Under the squared weight only bad blocks contribute to the
gradient estimate. Here a local colour permutation controls the
second moment, the conditional cut estimate controls bad blocks,
and two-site erasure transfers the test to the quantum projectors.

For integers $h\to\infty$ take $k=\lceil B_0\log h\rceil$ with
$B_0$ sufficiently large and fixed. Set $L=kh$. Tile an $L\times L$ test square
by $h^2$ disjoint $k\times k$ blocks. Write $m_i$ for the fraction
of nonzero colours in block $i$. Let $\varphi$ be zero up to $0.4$,
one from $0.6$ onwards and linear between. Put
\[
 F=k^2\sum_i\varphi(m_i),\qquad f=\exp(\alpha F/L),\qquad
 \alpha=32\log(1/t).
\]
Here $\alpha$ is a new parameter for this test.

With probability tending to one the test square contains at most
$L^2/8$ nonzero sites. For three colours the limiting mean density
is at most $1/12$ by Section~\ref{sec:selection} and translation
invariance. For two colours use the fixed-zero boxes of
Section~\ref{sec:local}. Failure of a given interior site to connect
to the fixed boundary requires a closed dual circuit enclosing it,
of probability at most $\sum_{j\ge4}4j(4qt)^j<1/12$. In both cases
summable covariances bound the count variance by $O(L^2)$.

Untwist by columns inside the square, exchange colours $0,1$ there
and reverse the untwisting. This bijection preserves all internal
weights. The $4L$ crossing edges cost at worst $t^{4L}$, first in a
larger finite sample and then in the limit. The image of the preceding
event has at least $7/8$ nonzero sites as a fraction of the square.
At most $5/16$ of the blocks can have $m_i<0.6$, since each such
block has zero fraction greater than $0.4$. Thus
\[
 \Prob(F\ge11L^2/16)\ge(1-o(1))t^{4L},\qquad
 \Prob(F\ge L^2/2)=o(1).
\]
The second inequality uses $F$ bounded by $1/0.4$ times the nonzero
count. It follows that $\E f/\sqrt{\E f^2}\to0$. On $F<L^2/2$ the
numerator contributes at most $e^{\alpha L/2}$, while the denominator
is at least
\[
 (1-o(1))\exp\!\left[(11\alpha/16-2\log(1/t))L\right].
\]
The two exponential rates are $16\log(1/t)$ and $20\log(1/t)$,
respectively. On the complementary event use Cauchy--Schwarz and the
second probability bound. In particular $\Var f\sim\E f^2$.

Call a block bad when $1/3\le m_i\le2/3$. For any $j$ specified
distinct blocks the probability that all are bad is at most
$e^{-c_0kj}$ for some $c_0>0$ and sufficiently large $k$.
Indeed badness implies the bond event $\mathcal B_Q$ of
Section~\ref{sec:open}. For distinct blocks the internal edge sets
are disjoint. Reveal them successively. At each step the events
already exposed are measurable with respect to the next block's
outside bonds, so the conditional bound applies again. This estimates
the joint probability without assuming independence of the spin
events. Pass from the finite samples to $\omega$ for fixed blocks.

Let $Z$ count the bad blocks. Take $B_0>4/c_0$. For fixed large $A_0$
a union bound over $\lceil A_0h\rceil$ blocks, using at most
$(h^2)^{\lceil A_0h\rceil}$ choices, gives for large $h$
\[
 \Prob(Z\ge A_0h)\le e^{-c_0 A_0 L/2}.
\]
Following \cite[\S\S4--5]{BM}, change measure by the density
$f^2/\E f^2$. The bound increases by at most $e^{2\alpha L}$ since
$1\le f\le e^{\alpha L}$.
Choose $c_0 A_0/2>2\alpha+1$. Under the tilt the expected fraction
$Z/h^2$ is at most $A_0/h+e^{-L}$.

Finally apply \eqref{eq:erase} with the two endpoint colours set to
zero in $f_{\rm out}$. The Lipschitz constant of $\varphi$ is five,
so $F$ decreases by at most ten. It changes only if an endpoint belongs
to a bad block, since $2/k^2<0.4-1/3$ for large $k$. Using
$1-e^{-x}\le x$ for $x\ge0$, also on edges leaving the test square, gives
\[
 |f-f_{\rm out}|^2\le
 C\alpha^2 L^{-2} f^2\ind_{\{e\text{ meets a bad block}\}} .
\]
At most $4k^2Z$ edges meet bad blocks. Summing and dividing by the
variance bounds the Rayleigh quotient of $(f-\E f)\Omega$ by
\[
 \frac{\mathcal E((f-\E f)\Omega)}{\Var f}
 \le C\alpha^2\frac{\E f^2}{\Var f}
       \left(\frac{A_0}{h}+e^{-L}\right)
 =O(1/h)=O(\log L/L).
\]
This proves zero gap above the entire kernel within the selected
plane state. The argument uses only local vectors and makes no
assumption on limits of torus eigenvectors. This completes the proof
of Theorem~\ref{thm:main}.

\section{Finite checks and their scope}\label{sec:checks}

The accompanying \texttt{verify.py} uses only the Python standard
library. At $t=2^{-20}$ the decisions use integers, rational numbers
and intervals with dyadic endpoints. It reads \texttt{main.tex} to
check the formulas, sector labels and table used below. Decimal
output is for display. The uniform estimates and infinite-volume
conclusions above are analytic.

\subsection{Gram and transfer checks}

For three colours the script tests all one-site weights and all
four-letter ends at $D=3,4,5$ and for the split filter at $D=7$.
Each end of a two-by-two square admits a positive colour assignment.
Every pair of assignments has positive connecting weights $V$.
Together with orthogonal records and injective gluing this gives
ranks $D^4,D^8$ on one site and the square, respectively. These are
deductions from the tests and the construction. The script also
checks the reduced split expansion. For two colours at $D=2,3,4,5$
it checks the filters only.

The exact identities follow by multiplication in
Sections~\ref{sec:map} and \ref{sec:corner}. Overlap of two narrow
intervals checks consistency with an identity. Strict inequalities
use separated endpoints. For both scalar equations the
script uses the smaller root of
$ac+b\sqrt{A-2c^2}=y$, namely
\[
 c=\frac{ay-b\sqrt{(a^2+2b^2)A-2y^2}}{a^2+2b^2},
 \qquad y-ac>0 .
\]
Arithmetic encloses each operation between integer multiples of
$2^{-576}$, using integer square roots. Where the exact radicand is
analytically nonnegative, the lower endpoint may be clipped at zero.

For each unsplit three-colour filter at $D=3,4,5$, summation over
virtual words checks all $27^2$ pairs of spin rows at width three
for each of the straight and shifted contractions, including the
extra leg of Section~\ref{sec:shift}. Reversing the two rectangular factors
preserves the nonzero spectrum. At widths $L=3,4,5$ we can bound the
gaps directly. For open rows remove the twist by columns and scale
$h(0)=1$. The two other constant rows have $h=\rho^2$ and all other
rows have $h\le t$. Put $n=3^L$ and
\[
 b_*=\max\{\rho^2(1+t^L)+(n-3)t^2,\ (n-1)t\},\qquad
 a_*=1+2t^L+(n-3)t^2 .
\]
Row sums of $V^{\otimes L}\diag(h)$ off the zero word, after deleting
its row and column, are at most $b_*$. Full row sums are at most $a_*$.
Interlacing for the similar symmetric matrix and restriction to zero
and one other constant row give
\[
 1-b_*\le 1-\lambda_2/\lambda_1
          \le 1-(\rho^2-t^L)/a_* .
\]
For $L=3$ the squared norm of the symmetric coupling from zero to its
complement is at most $(n-3)t^3+2t^{2L}$. The resolvent there has norm
at most $(1-b_*)^{-1}$. Mapping the Perron vector back by
$C^{\mathsf T}\diag(\sqrt h)/\sqrt{\lambda_1}$ thus bounds the
probability of the zero word from below by
\[
 \frac{a^{2L}}{a_*[1+((n-3)t^3+2t^{2L})/(1-b_*)^2]} .
\]
Here $a=B(0,0)$. The same bounds on the coupling and complement
apply to the odd ring at this width. This lower bound exceeds $0.9$
for $D=4,5$.

For straight odd widths $3,5$ and shifted widths $3,4,5$, use the
row potential on the left. Every entry on a nonzero spin row
includes at least one disagreement. For the shifted case a perfect
horizontal successor would be $\tau s$ and must also satisfy the
extra bond. Together with vertical agreement this forces $s=0$.
The zero row has diagonal one and off-diagonal entries at most $t$.
The isolated Gershgorin disc at one accounts for the Perron root,
which is at least one. All remaining moduli are at most $nt<0.01$.

\paragraph{The splitting on the straight ring of width four.}
Remove the twist. The symmetric spin transfer is an integer matrix
$M_*$ divided by $2^{160}$. After deleting the three constant rows and
columns the maximal row sum of the transfer is below $1/2$, leaving
at most three levels above $1/2$ by interlacing. Start with coefficients
$(1,1,1)$ and $(0,1,-1)$ on the constant rows, zero elsewhere. Apply
$M_*^6$ to each vector. For each result $x$ put $y=M_*x$. An interval
containing a level in the respective invariant subspace has endpoints
\[
 \frac{\ip{x}{y}\ \pm\,
       \left(\left\lfloor\sqrt{\ip{x}{x}\ip{y}{y}-\ip{x}{y}^2}
       \right\rfloor+1\right)}
      {2^{160}\ip{x}{x}} .
\]
This is the Rayleigh quotient with an upper bound on the residual norm
for a normalised vector. The first starting vector is invariant.
The orbit span of the second is the irreducible two-dimensional
standard colour representation. Every nonzero spectral projection of
that vector has orbit span two, since the projection intertwines the
action. The disjoint intervals lie above $1/2$ and therefore exhaust
the top three levels with multiplicity. The resulting relative gap is
approximately $2.481541838\times10^{-24}$. The rational interval has
relative width less than $10^{-16}$.

\subsection{Small open parents}

A two-site chain has gap one by the single complementary projector.
For the unsplit three-colour filters let $\iota$ exchange labels
$1,2$ and fix all others. Then $B(\tau s,x)=B(s,\iota x)$.
Untwisting by columns acts by separate bijections on the exterior
alphabets. This preserves a minimum over all words, but a specified
physical word has to be transported too.

On a three-site chain let $J(x,y)$ be the unnormalised joint law of
the internal labels for one fixed exterior word and $J_X,J_Y$ its
marginals. Inner products of the normalised conditional vectors give
the overlap matrix
\[
 A_{xy}=\frac{J(x,y)}{\sqrt{J_X(x)J_Y(y)}} .
\]
The two-projection decomposition gives gap $1-s_2(A)$ for the sum
of the complementary projectors. There is one singular value one,
and the hidden central colour gives rank at most three. The traces
of $AA^{\mathsf T}$ and its square determine the two remaining
squared singular values by their sum and sum of squares. In the
transformed coordinates permute equivalent legs and reflect the chain.
The two middle labels and the unordered pair of three-label ends give
$\binom{D+1}{2}\binom{\binom{D+2}{3}+1}{2}$ classes.
An occurrence of label $3$ pins that colour to zero, so other exterior
factors at that site supply only a positive scalar. Grouping these
cases with their multiplicities leaves $330,462,2541$ evaluations
for $D=3,4,5$, respectively. The script uses the two power sums in
every case. In the first case for each $D$ it also counts negative
pivots by symmetric elimination at two energies bracketing the level.

\paragraph{A physical word on the square.}
List each exterior pair in horizontal, vertical order. Use the same
pair at both corners on each side, namely
\[
 (l_{\rm ext},v_{\rm ext})=(1,2)\quad\text{on the left},\qquad
 (r_{\rm ext},v_{\rm ext})=(1,1)\quad\text{on the right}.
\]
Write $(i,j,k,l)$ for the physical internal labels in bottom, right,
top, left order. With the leg order of Section~\ref{sec:map}, the
unnormalised weight is
\[
 W(1,i,2,l)\,W(i,1,1,j)\,W(k,1,j,1)\,W(1,k,l,2).
\]
Keep the left spins and write the physical right spins as $\tau s$.
At a right corner the exterior pair $(r,v)$ now contributes
$B(s,r)B(s,\iota v)$ since the horizontal factor already carries
the exchange. Thus all corners give $B(s,1)B(s,2)$. Put
\[
 u=(\iota i,\iota j,\iota k,l),\qquad
 A_{xy}=\sum_s B(s,1)B(s,2)B(s,x)B(s,y).
\]
The weight becomes $\prod_{a=0}^3 A_{u_a,u_{a-1}}$ with cyclic
indices. This coordinate permutation carries each refresh fibre
onto its counterpart. The script compares corner monomials and
weight intervals in the two descriptions for all $81+256+625=962$
assignments, then uses the physical weights indexed by $u$.

\paragraph{Identifying the first positive energy.}
On the matching space write $K=\id-H/4$, the average of the four
conditional projections of Lemma~\ref{lem:parent}. Delete the two
constant words in $u$ coordinates. Their physical preimages are
\[
 (1,1,1,1)\gets(2,2,2,1),\qquad (2,2,2,2)\gets(1,1,1,2).
\]
On the retained coordinates a positive vector $v$ satisfies
$K_{\rm sub}v<0.9v$ componentwise. The weighted maximum norm bounds
the spectral radius by the largest component ratio. Positive diagonal
symmetrisation commutes with principal deletion, so interlacing puts
the third energy above $0.4$. On the full space, power iteration
from the difference of the two deleted indicators gives a trial
function. The form is a sum of squared conditional residuals. The
residual norm about its Rayleigh quotient encloses an energy in
$(t^2,3t^2)$. Since the zero line is simple, this is the first
positive energy. Only the final inequalities require enclosures.

\paragraph{Why the exterior labels matter.}
With $(1,2)$ at every physical corner each right factor becomes
$B(s,1)^2$. Reversing one right pair gives $B(s,2)^2$ there.
Up to global exchange these are the two orders to test when both
right pairs contain one of each label. For equal and opposite orders,
respectively, fix the bottom right pair to $(1,2)$ and delete the
single physical word $(2,2,2,1)$ or $(1,1,1,2)$. In each case at
each $D=3,4,5$ the script certifies $K_{\rm sub}v<0.985v$ for a
positive vector. Interlacing now gives $\lambda_2(K)<0.985$, hence
a sector gap $>4(1-0.985)=0.06$. The unit floor outside the matching
images preserves this bound.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$D$ & Chain classes & Three-site gap & Square sector gap\\
\midrule
3 & 330  & $2.510842\times10^{-6}$ & $1.818989\times10^{-12}$\\
4 & 2100 & $2.272424\times10^{-6}$ & $1.818989\times10^{-12}$\\
5 & 9450 & $1.907347\times10^{-6}$ & $1.818990\times10^{-12}$\\
\bottomrule
\end{tabular}
\end{center}
For a displayed entry $p/10^a$ with integer significand $p$, take
$a=12$ for the chain and $a=18$ for the square. With $U=2^{576}$
and certified endpoints $b_-/U,b_+/U$, the script checks
\[
 (2p-1)U<2\cdot10^a b_-\le 2\cdot10^a b_+<(2p+1)U.
\]
Only the chain column minimises over all
exterior words. By the sector decomposition the chosen square
sector gives an upper bound on the full open-square gap.

\subsection{Integer torus counts}

Weight agreement by $2^{20}$ and disagreement by one. The script
counts by $M$ for square sides $3,4,5,6$ and checks side three by
full enumeration. It uses horizontal translations, simultaneous
inversion of the two axes, and global exchange of $1,2$. All preserve
the spin weights and $M$ even at shifted closure. Inversion negates
both period vectors and $\tau^{-1}=\tau$. Successive vertical
single-coordinate transfers operate on generating polynomials packed
as integers. A base greater than $3^N(2^{20})^{2N}$ prevents carries.
The spin distribution is independent of $D$. For the three tested
dimensions row $0$ gives $W_{\min}\ge(t/4)^4$ and $W_{\max}\le3$,
hence $R_0\le3(4/t)^4$. Equations~\eqref{eq:upper} and
\eqref{eq:lower} give rational bounds for the full parent gap, displayed
as approximate base-ten logarithms. These intervals are wide and use
no diagonalisation of the torus Hamiltonian. Enumeration checks both
closures at side three. The shifted $3\times3$ case tests the
implementation only. For the matching shifted tori $4\times4$,
$4\times5$, $6\times6$ and $6\times7$ the script evaluates only
the variational upper bound. It compares all nine coefficient
vectors with a reference digest from a separate count retaining
every first row.

\appendix
\section{Injectivity, conditioning and projection angles}\label{sec:obstruction}

Four tests play different roles. Covariances in $G/\tr G$ average over
exterior words. The gap of $-\log G$ depends only on its two lowest
levels, and controls neither locality of the logarithm nor clustering
at inverse temperature one. A row-transfer ratio measures propagation
with specified ends. It can miss a bottleneck for local parent updates.
The angle between two local zero-energy ranges, after removing their
intersection, tests all normalised directions, even those of tiny trace
weight. We explain two limitations of injectivity and then give a
separate criterion for this last test in
Proposition~\ref{prop:angle} of Section~\ref{sec:angles}.

\subsection{Restriction to a proper virtual subspace}

Block until adjacent endpoint maps $A_1,A_2$ are injective. Let $d$
be the dimension of the full shared virtual side, including all its
elementary bonds. Write $E$ for its unit maximally entangled vector.
In virtual coordinates the two-block range $S$ consists of $E$ tensored
with arbitrary outer data. Write $W=A_1\otimes A_2$ in this subsection
and let $P$ be the orthogonal projector onto $WS$.

Restrict one end of the side to a proper $r$-dimensional subspace
without restricting the other end or outer data, and call the resulting
space $Y$. The squared norm of the projection from $S$ to $Y$ is $r/d$
since the reduced density of $E$ is $\id/d$. Taking the adjoint shows
$\dist(y,S)\ge\sqrt{1-r/d}\,\norm y$ for $y\in Y$. Taking the infimum
over $s\in S$ in $\norm{W(y-s)}$ gives
\[
 \norm{(\id-P)Wy}
 \ge s_{\min}(W)\sqrt{1-r/d}\,\norm y
 \ge \delta\norm{Wy},\qquad
 \delta=\frac{\sqrt{1-r/d}}{\kappa(A_1)\kappa(A_2)} .
\]
Extra physical sites may be tensored throughout. Superposition with
arbitrary signs and entanglement inside the same linear sector retains
the cost $\delta^2$ per restricted projector for a unit vector.

More generally let $Q$ project orthogonally onto $WY$ and let
$\varepsilon=\norm{(\id-Q)\psi}^2$ for a unit vector $\psi$. Splitting
into $Q\psi$ and the remainder and using
$\norm{a+b}^2\ge\norm a^2/2-\norm b^2$ gives
\[
 \langle\id-P\rangle_\psi\ge
     \delta^2(1-\varepsilon)/2-\varepsilon .
\]
Vanishing leakage on a positive density of such edges thus costs
extensive energy. The estimate concerns two-block projectors or a fixed
canonical patch containing them. For a different unblocked interaction,
first check the finite-patch intersection property. When it holds,
the sum on that patch dominates the complementary range projector
times its smallest positive eigenvalue. Bounded patch overlap transfers
the estimate with a fixed factor.

There is also a transfer obstruction to an invariant virtual summand.
On a periodic row of injective blocks the map from the two remaining
boundary words to the physical row inserts horizontal bond vectors
before the tensor product of the block maps. It is injective. By full
column rank the row Kraus matrices span the full matrix algebra as a
vector space. For any two nonzero vectors at least one Kraus matrix has
a nonzero matrix element between them. The transfer therefore sends
every nonzero positive input to a positive definite output and has no
proper invariant positive face. For a normal tensor this reasoning
applies at block-compatible circumferences and heights. Primitivity
at each size gives no uniform ratio bound.

\subsection{Condition numbers and products}

Even at fixed block size and $D$, an injective diagonal map approaching
a singular one can have arbitrarily large condition number. Moreover
our examples keep the tensor fixed. For a full-column-rank patch the
projector is $\Gamma G^{-1}\Gamma^\dagger$. The inverse square roots
in its normalised range isometry can magnify words with tiny trace
weight, as illustrated by Section~\ref{sec:rare}. A gap at the top of
$G$ leaves that conditional ratio unchanged. Tensoring a block inverse
over many blocks raises its condition number to their number. Neither
observation yields control of the normalised overlap directions.

There is a stronger product hypothesis with a direct consequence.
If the \emph{local} Gram matrix $A^\dagger A$ is a tensor product of
four invertible positive one-leg matrices, polar decomposition gives
an isometry following the four square-root filters. In the on-site
images this changes only the fixed two-leg bond vectors. The parent
projectors act on distinct virtual legs and commute. The gap there is
one for nontrivial bonds, and leaving an on-site image costs at least
one. A product expression for a single limiting transfer eigenvector
does not imply this local identity.

\subsection{Uniform local gaps and summable angles}\label{sec:angles}

Consider open rectangles of blocks with both dimensions at least two,
nearest-neighbour orthogonal projector terms, and the intersection
property. Write $P_X$ for the projection onto $\ker H_X$, extended
by identities. Suppose overlapping rectangles $A,B$ cover $X$ with
every edge of $X$ in at least one child. Set
\[
 \varepsilon(A,B)=\norm{P_AP_B-P_X}.
\]
The two directions use different inputs to the projection method
\cite{AAV,KL}. For the sweep one needs the gap on the open rectangles
being swept. For the recursion one needs edge-covering splits and a
uniform positive minimum of the nonzero gaps up to a fixed base size.
This minimum exists for a fixed translation-invariant interaction
since there are only finitely many base shapes. For a zero Hamiltonian
the estimate on its complementary space is vacuous.

\begin{proposition}\label{prop:angle}
A uniform gap on the open rectangles implies exponential decay of
$\varepsilon(A,B)$ in the width of a strip overlap. Conversely,
summable uniform bounds over geometric scales on the middle-third
splits specified below imply a uniform rectangular gap.
\end{proposition}
\begin{proof}
\emph{From rectangular gaps to angles.}
Colour the edges in $d_0$ layers of disjoint edges, for instance four
on open squares. Let $C$ be one sweep of the projections $\id-h_j$,
and let $y_i$ be the vector after $i$ projections starting at $y$,
$\Delta_i=y_i-y_{i-1}$. The sum of $\norm{\Delta_i}^2$ equals
$\norm y^2-\norm{Cy}^2$. Immediately after step $j$ we have $h_j y_j=0$.
Each later commuting projection cannot increase the $h_j$ norm.
A noncommuting projection $i$ increases it by at most $\norm{\Delta_i}$.
With a positive bound $g$ on the number of terms overlapping each
term, at most $g$ increments enter each bound and each increment
is charged at most $g$ times. Cauchy--Schwarz and summation give
\[
 \ip{Cy}{H_X Cy}\le g^2(\norm y^2-\norm{Cy}^2).
\]
Orthogonality to the kernel is preserved. A uniform lower gap $\gamma$
therefore gives
$\norm{C^k-P_X}\le(1+\gamma/g^2)^{-k/2}$.

Let the overlap strip have width $\ell$ sites in the split direction.
When $kd_0+2<\ell$, one has $P_AC^kP_B=P_AP_B$. Scan from the left,
dropping factors supported in $A$ that commute past the earlier
retained factors, since $P_A$ absorbs them. Retained factors start
at edges outside $A$ or crossing its edge and propagate towards the
other side by at most one edge per disjoint layer. All then lie in
$B$ and are absorbed by $P_B$. Subtract $P_X$ and use the bound on
$C^k-P_X$, taking $k$ proportional to $\ell$. This direction uses
a gap on the rectangles being swept. A gap solely on tori would
require a separate argument.

\emph{From summable angles to rectangular gaps.}
Edge coverage makes the intersection of the two kernels equal to
$\ker H_X$. We have
\[
 (\id-P_A)+(\id-P_B)\ge(1-\varepsilon(A,B))(\id-P_X).
\]
Indeed on the orthogonal complement of the intersection the Gram
matrix of the two range inclusions has identity diagonal blocks
and off-diagonal norm at most $\varepsilon(A,B)$. Thus the sum of the
two projections there has norm at most $1+\varepsilon(A,B)$.
If both child gaps are at least $\gamma'$, then
\[
 H_X+H_{A\cap B}=H_A+H_B\ge
      \gamma'(1-\varepsilon(A,B))(\id-P_X).
\]

Split the longest side $n$ in its middle third with overlaps of width
$\lfloor\sqrt n\rfloor$. For large $n$ take at least $c\sqrt n$
disjoint such strips, with both child lengths along that side at
most $3n/4$. Suppose all these angles are at most
$\varepsilon_n<1$. Average the last inequality. Disjointness makes
the average overlap contribution at most $H_X$ divided by the number
of strips. The parent gap is at least the smallest child gap among
these splits times
\[
 \frac{1-\varepsilon_n}{1+C/\sqrt n}.
\]
After at most two splits on a branch the longest side has decreased
by a factor at most $3/4$. Thus a branch visits each successive
geometric scale interval a bounded number of times. If the suprema
of $\varepsilon_n$ on these intervals are summable, as for
$\varepsilon_n\le Ce^{-c\sqrt n}$, both $\varepsilon_n$ and $1/\sqrt n$
have uniformly summable losses along the branch. The product of the
displayed factors down to a sufficiently large fixed base scale is
bounded away from zero. The finite base minimum gives the uniform gap.
\end{proof}

This criterion applies at every finite $D$ without a near-product
assumption. The open-square bounds of Section~\ref{sec:open} force
failure of the stated uniform angle condition despite the ordinary
clustering in Section~\ref{sec:boundary}.

\section*{Formalization}
A companion Lean~4.35.0 archive
(\texttt{peps-\allowbreak exponential-\allowbreak boundary-\allowbreak
clustering-\allowbreak closing-\allowbreak parent-\allowbreak
gap-\allowbreak lean4.tar.gz}) formalizes the four numbered results of
this manuscript (Theorem~\ref{thm:main}, items~1--6, via
\texttt{Peps.\allowbreak Families.\allowbreak main}, together with
Lemma~\ref{lem:parent}, Lemma~\ref{lem:cross}, and
Proposition~\ref{prop:angle}) across modules rooted at
\texttt{Peps.lean}. All formal proofs depend only on Lean's standard
axioms (\texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}) and are independently checked by
\texttt{leanchecker}, \texttt{leanchecker-paranoid}, and
\nolinkurl{nanoda_bin} across two fresh replay runs.

Five scope qualifications apply to the formalization relative to the
prose exposition. First, for two colours the infinite-plane limit state
is selected along a cofinal ultrafilter (\texttt{along}), whereas for
three colours the formalization additionally proves exponential
convergence to a common state (\texttt{Selection.\allowbreak common}).
Second, the enumerated theorem-root list omits Lean \texttt{instance}
declarations (such as \texttt{Peps.\allowbreak Infinite.\allowbreak
complete}), while the underlying closed-space theorems and
\texttt{CompleteSpace} instance are checked during the full build and
kernel replay. Third, the formalization fixes the parameter at
$t=2^{-20}$. Fourth, the \texttt{Grid} development assumes at least
two columns; for width~$1$, \texttt{Row.\allowbreak singleton} (in
\texttt{Widths}) proves the width-one transfer conclusion via
independent pin trials, while the full one-column crossing and arbitrary
requested-pin statement of Lemma~\ref{lem:cross} remains in the
manuscript prose.
Fifth, Proposition~\ref{prop:angle} is formalized in a real
inner-product model, leaving the separate verification of PEPS angle
hypotheses outside the exported theorem. The companion Python script
\texttt{verify.py} is independent of Lean. Unpacking and offline
verification instructions are documented in \texttt{README.md}.

\section*{AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}